\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs,xcolor}
\usepackage[a4paper,textwidth=155mm,textheight=244mm,centering,headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{RGB}{19,66,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={},pdftitle={Large values of prime Weyl sums and a linear bound in the Waring--Goldbach problem}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathfrak M}
\newcommand{\m}{\mathfrak m}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\J}{\mathfrak J}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\ta}{\tau_k}
\newcommand{\thk}{\theta_k}
\newcommand{\B}{\mathcal B}
\newcommand{\Ac}{\mathcal A}
\newcommand{\BL}{\textup{(BL)}}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\begin{document}
\title[Prime Weyl sums and the Waring--Goldbach problem]{Large values of prime Weyl sums and a linear bound\\ in the Waring--Goldbach problem}
\author[Victor Zhenyu Guo]{Victor Zhenyu Guo}

\address{School of Mathematics and Statistics, Xi'an Jiaotong University, Xi'an, Shaanxi, China.}

\email{guozyv@xjtu.edu.cn; vzguo@foxmail.com}
\date{}
\begin{abstract}
Assuming weak Bombieri--Lang over $\Q$, which is claimed to be proved recently, we obtain $H(k)\le 2k+1$ for $k\ge3$, with the bound $2k+2$ when $2k=(p-1)p^\nu$ for an odd prime $p$ and $\nu\ge1$. As a main technique, we prove an unconditional large-value estimate of exponent $4+\varepsilon$ for weighted prime Weyl sums of degree $k\ge3$ on dyadic intervals. Moreover, we also prove that every sufficiently large odd integer $n$ with $9\nmid n$ is a sum of seven distinct prime cubes.
\end{abstract}
\maketitle
\section{Introduction}
Fix an integer $k\ge3$. For each prime $p$ write $\nu_p=v_p(k)$, and put
\[
 q_p=\begin{cases}2^{\nu_p+2}& p=2,\ 2\mid k,\\ p^{\nu_p+1}&\text{otherwise},\end{cases}
 \qquad K(k)=\prod_{p-1\mid k}q_p.
\]
As in Kumchev and Wooley \cite{KW}, let $H(k)$ be the least positive integer $s$ such that every sufficiently large $n\equiv s\pmod{K(k)}$ is a sum of exactly $s$ prime $k$th powers, with repetitions allowed.

Let $\mathcal P$ be the set of primes. For $n\in\Z$ and $s\ge1$ define
\[
 R_{k,s}(n)=\#\bigl\{(p_1,\ldots,p_s)\in\mathcal P^s:
 p_1^k+\cdots+p_s^k=n,\quad p_i\ne p_j\ \text{for }i<j\bigr\}.
\]
The first subscript is the exponent and the second is the number of summands. We count ordered tuples of distinct primes without weights. For fixed $k$ we write $R_s(n)=R_{k,s}(n)$, so in particular $R_{2k}(n)=R_{k,2k}(n)$.

For large $k$, Hua \cite{Hua} obtained $H(k)\le 4k\log k+2k\log\log k+O(k)$. Kumchev and Wooley \cite{KW16} reduced this to $(4k-2)\log k+k-7$. Their subsequent bound \cite[Theorem 1]{KW} is
\[
 H(k)\le (4k-2)\log k-(2\log 2-1)k-3.
\]
We obtain a linear bound by combining a critical mean value estimate with an analysis of the local conditions at $2k+1$ variables.

In the 11 December 2026 version of \cite{Voj}, OpenAI claims a proof of the strong Bombieri--Lang conjecture (Theorem~C). We use only the following weak form over $\Q$ \cite[Conjecture 1.1]{DW}.

\smallskip
\noindent\textbf{(BL)}\quad
\emph{Let $W$ be a smooth, projective, geometrically integral variety over $\Q$ with $\dim W>0$. If the canonical bundle $K_W$ is big, then $W(\Q)$ is not Zariski dense in $W$.}
\smallskip

Section~\ref{sec:inputs} explains how \BL\ follows from Theorem~A of \cite{Voj}. Under \BL, Davidson and Wooley \cite[Theorem 1.2]{DW} obtain the $2k$th moment bound for integer $k$th powers used below. Dirichlet GRH, which follows from the extended Riemann hypothesis claimed in \cite{ERH}, enters only the power-saving error terms (Section~\ref{sec:major}).

\begin{theorem}\label{thm:H}
Assume \BL. For every $k\ge3$ we have
\[
 \boxed{H(k)\le 2k+1+\chi_k},\qquad
 \chi_k=\begin{cases}
 1& 2k=(p-1)p^\nu,\quad p>2\ \text{prime},\ \nu\ge1,\\
 0& \text{otherwise}.
 \end{cases}
\]
At the indicated number of summands, all sufficiently large integers in the defining progression have a representation by distinct primes.
\end{theorem}

The table compares the best previous unconditional bounds for $H(k)$ known to us, including preprints, with those of Theorem~\ref{thm:H} under \BL.
\begin{center}
\smallskip
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{0.94\linewidth}{@{\extracolsep{\fill}}l*{9}{r}@{}}
\toprule
$k$ & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\
\midrule
Previous & 8 & 13 & 21 & 32 & 45 & 57 & 69 & 81 & 93\\
Theorem~\ref{thm:H} & 8 & 9 & 11 & 13 & 15 & 17 & 20 & 22 & 23\\
\midrule
$k$ & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\
\midrule
Previous & 107 & 121 & 134 & 149 & 163 & 177 & 193 & 207 & 223\\
Theorem~\ref{thm:H} & 25 & 27 & 29 & 31 & 33 & 35 & 37 & 39 & 41\\
\bottomrule
\end{tabular*}
\end{center}
\smallskip
For cubes, Ding, Li, Liu, Sun and Zhao \cite{Ding} recently improved Hua's bound of nine \cite[Chapter VIII]{Hua} to eight, with distinct primes. Kawada and Wooley \cite{KaW} obtained $H(4)\le14$ and $H(5)\le21$. Zhao \cite{Zhao} proved $H(4)\le13$ and $H(6)\le32$. The remaining previous bounds are due to Kumchev and Wooley \cite[Theorem 2]{KW}. In the quadratic case, outside the scope of Theorem~\ref{thm:H}, Green and Peluse \cite[Theorem 1.1]{GP} recently proved that four prime squares suffice for every sufficiently large $n\equiv4\pmod{24}$.

\subsection*{Seven prime cubes}
Since $K(3)=2$, the progression for seven prime cubes consists of all odd integers. For every prime $p\ne3$ one has $p^3\equiv\pm1\pmod9$. If exactly $j$ of the seven signs are positive, their sum is $2j-7$. Hence
\[
 \{2j-7\bmod 9:0\le j\le7\}=\{\pm1,\pm3,\pm5,\pm7\}\bmod 9=(\Z/9\Z)\setminus\{0\}.
\]
Thus $9\nmid n$ is precisely the condition for solubility in units modulo $9$. If $9\mid n$, every representation must use $3^3$. For odd $n>27$ in this class write $n=18u+27$. Then
\begin{equation}\label{eq:forced3}
            R_{3,7}(18u+27)=7R_{3,6}(18u)\qquad(u\ge1).
\end{equation}
Indeed, a tuple counted by $R_{3,6}(18u)$ cannot contain $3$, since five signs cannot sum to $0$ modulo $9$. Inserting $3$ in any of the seven positions gives the factor $7$.

For $s=6,7,8$, let $\mathcal E_s(N)$ count the positive integers $n\le N$ in the respective classes
\[
\begin{array}{ll}
 s=6:& n\ \text{even},\quad n\not\equiv\pm1\pmod 9,\\
 s=7:& n\ \text{odd},\quad 9\nmid n,\\
 s=8:& n\ \text{even}
\end{array}
\]
having no representation by $s$ prime cubes, with repetitions allowed. Zhao \cite{Zhao} obtained
\[
 \mathcal E_6(N)\ll N^{3/4+\eps},\qquad
 \mathcal E_7(N)\ll N^{1/2+\eps},\qquad
 \mathcal E_8(N)\ll N^{1/6+\eps}
\]
as recorded by Ren and Yao \cite[p.~23]{RY}. The result of Ding et al.~\cite{Ding} gives $\mathcal E_8(N)\ll1$. Under the cubic Hasse--Weil hypothesis $\mathrm{HW}_3$, Ren \cite[Theorem 2]{Ren} proved a seven-cube asymptotic formula for odd $n$ with $9\nmid n$.

Talmage \cite[Corollary 1.2]{Tal} states that seven prime cubes suffice for all sufficiently large odd integers under Hooley's hypothesis. The local obstruction above requires a separate argument for odd multiples of $9$. When repetitions are allowed, adjoining $3^3$ transfers the bound for $\mathcal E_6$ to this progression, giving $O(N^{3/4+\eps})$ exceptions among all odd integers up to $N$.

\begin{theorem}\label{th:cubes}
Assume \BL. Every sufficiently large odd integer $n$ with $9\nmid n$ is a sum of seven distinct prime cubes.

Let $P\in\Z[x]$ have degree $d\ge1$ and positive leading coefficient. The odd multiple $18P(m)+27$ of $9$ has such a representation for all but $O_{P,\eps}(M^{1/4+\eps})$ positive integers $m\le M$. For $d=3$ the number of failures in $M<m\le M+M^{1/3}$ is $O_{P,\eps}(M^{1/8+\eps})$.
\end{theorem}
Taking $P(m)=m$ gives $O(N^{1/4+\eps})$ exceptions among all odd integers up to $N$, now with distinct primes. For $P(m)=m^3$, applying this bound up to $18M^3+27$ would give only $O(M^{3/4+\eps})$ exceptional parameters. The saving comes from the additive structure of the exceptional set. Theorem~\ref{th:cubes} allows individual exceptions and does not imply $H(3)\le7$.

\subsection*{Large values of prime Weyl sums}
Put
\[
 \ta=\max\left\{2^{1-k},\frac1{k(k-1)}\right\},\qquad
 \thk=\frac{1-\ta}{k},\qquad e(t)=\exp(2\pi it).
\]
Write $\T=\R/\Z$ with normalised Lebesgue measure. For $|a_p|\le1$ put
\[
 g_X(\alpha;a)=X^{-1}\sum_{X<p\le2X}a_p e(\alpha p^k),\qquad
 F_X(\alpha;a)=X^{-1}\sum_{p\le X}a_p e(\alpha p^k).
\]
\begin{theorem}\label{th:large}
Let $k\ge3$, $0<\xi<\ta/2$ and $\lambda_0=X^{-\ta/2+\xi}$. Uniformly for $\lambda_0\le\lambda\le1$ and $|a_p|\le1$,
\begin{align}
 |\{\alpha\in\T:|g_X(\alpha;a)|\ge\lambda\}|&\ll_{k,\xi,\eps} X^{-k}\lambda^{-4-\eps},\label{eq:large}\\
 |\{\alpha\in\T:|F_X(\alpha;a)|\ge\lambda\}|&\ll_{k,\xi,\eps} X^{-k}\lambda^{-\max(k,4)-\eps}.\label{eq:largeinit}
\end{align}
Both exponents are best possible up to $\eps$. For $k\ge4$ even the choice $a_p=1$ gives
\begin{equation}\label{eq:endpoint}
 \sup_{\lambda_0\le\lambda\le1}X^k\lambda^4
       |\{\alpha\in\T:|g_X(\alpha;1)|\ge\lambda\}|\gg_{k,\xi}\log X .
\end{equation}
\end{theorem}
Theorem~\ref{th:large} is unconditional. We make no claim about the loss at the cubic endpoint. In particular, for every fixed $r>4$, integration of \eqref{eq:large} with $\eps<r-4$ gives
\[
 \int_{|g_X(\alpha;a)|\ge\lambda_0} |g_X(\alpha;a)|^r\dd\alpha
       \ll_{k,\xi,r} X^{-k}.
\]
Henriot and Hughes \cite[Theorem 4.1]{HH} prove a truncated restriction estimate for integer powers with general $\ell^2$ coefficients. Extending our coefficients by zero off the primes and applying Chebyshev's inequality gives, for $\lambda\ge\lambda_0$,
\[
 |\{\alpha:|g_X(\alpha;a)|\ge\lambda\}|
       \ll_{k,\xi,\eps} X^{-k}\lambda^{-2k-\eps}.
\]
At this threshold \eqref{eq:large} replaces $2k$ by $4$ for bounded coefficients supported on primes.

For $a_p=1$, the pointwise bounds of Kumchev \cite[Theorem 3]{Kum} and Kumchev and Wooley \cite[Lemma 2.2]{KW} already imply
\[
 |\{\alpha:|g_X(\alpha;1)|\ge\lambda\}|
   \ll X^{-k+\eps}\lambda^{-4}
 \quad(\lambda\ge X^{-\rho+\xi}),\qquad
 \rho=\begin{cases}1/14&k=3,\\ \ta/3&k\ge4.\end{cases}
\]
Indeed, such an $\alpha$ lies on an arc $q+X^k|q\alpha-b|\le Q$ with $(b,q)=1$ and $Q=X^{\eps/2}\lambda^{-2}$ for $X$ sufficiently large. Their total length is at most $2QX^{-k}\sum_{q\le Q}\varphi(q)/q\ll X^{-k}Q^2$. For cubes, \eqref{eq:large} lowers the threshold from $X^{-1/14+\xi}$ to $X^{-1/8+\xi}$ and allows arbitrary bounded coefficients. The proof exploits the coprimality of distinct primes in \eqref{eq:comp}. For the full sum the strict inequality $\max(k,4)<2k$ in \eqref{eq:largeinit} makes the large values on the minor arcs negligible in \eqref{eq:high}.

\subsection*{Counting representations}
Hua's classical asymptotic formula \cite[Chapter VIII]{Hua} applies for $s>2^k$. For large $k$, Anderson, Cook, Hughes and Kumchev \cite[\S1]{ACHK} discuss the range $s\ge k^2-k+O(\sqrt k)$ for the logarithmically weighted count. Our asymptotic formula under \BL\ starts at $s=2k+1$ and counts ordered tuples of distinct primes without logarithmic weights.

For $s\ge 2k$ define
\begin{align*}
 C(q,a)&=\frac1{\varphi(q)}\sum_{x\bmod q}^{*}e(ax^k/q),&
 \Sg_s(n)&=\sum_{q\ge1}\sum_{a\bmod q}^{*}C(q,a)^s e(-na/q),\\
 w(y)&=\begin{cases}y^{1/k-1}/\log y&y\ge2^k,\\0&y<2^k,\end{cases}&
 \J_s(n)&=w^{*s}(n),\qquad L_s(n)=L_{k,s}(n)=\Sg_s(n)\J_s(n).
\end{align*}
The star on a sum indicates units, and $w^{*s}$ is the $s$-fold convolution on $\R$. Let $\Ac_s=\{n\in\Z:n\ge2,\ \Sg_s(n)>0\}$. We prove that
\begin{equation}\label{eq:density}
 \Sg_s(n)\asymp_{k,s}1\quad(n\in\Ac_s),\qquad
 \J_s(n)\sim\frac{\Gamma(1/k)^s}{\Gamma(s/k)}
                  \frac{n^{s/k-1}}{(\log n)^s}.
\end{equation}
\begin{theorem}\label{thm:R}
Assume \BL. For every fixed $s\ge2k+1$ and $A>0$, as $n\to\infty$,
\begin{equation}\label{eq:main}
 R_s(n)=L_s(n)+O_{k,s,A}\big(n^{s/k-1}(\log n)^{-A}\big).
\end{equation}
Under Dirichlet GRH as well, the error is $O_{k,s,\eps}(n^{s/k-1-\ta/(2k)+\eps})$.
\end{theorem}
Keeping the convolution in the main term retains the variation of the prime density. A power saving would in general be lost on replacing $\J_s$ by its leading equivalent.

\subsection*{The critical number of variables}
For $A>2k$ write
\[
 \B_A=\{n\in\Ac_{2k}:|R_{2k}(n)-L_{2k}(n)|>n(\log n)^{-A}\}.
\]
For a nonnegative function $b$ of finite support on $\Z$ let
\[
 Z(b)=\sum_n b(n),\qquad
 E_h(b)=\sum_t\left(\sum_{n_1+\cdots+n_h=t} b(n_1)\cdots b(n_h)\right)^2 .
\]
Write $E_h(B)=E_h(\1_B)$ for a finite set $B$.
\begin{theorem}\label{th:energy}
Assume \BL. For every fixed integer $h\ge1$ and every $b\ge0$ supported on $\B_A\cap[1,N]$, we have
\begin{equation}\label{eq:energy}
                 Z(b)^{2h}\ll_{k,h,A,\eps} N^{\thk+\eps}E_h(b).
\end{equation}
If Dirichlet GRH is also assumed, replace $\B_A$ by
\[
 \B^{(\eta)}=\{n\in\Ac_{2k}: |R_{2k}(n)-L_{2k}(n)|>n^{1-\eta}\},
 \qquad 0<\eta<\frac{\ta}{2kh}.
\]
Then \eqref{eq:energy} holds with exponent $\thk+2h\eta+\eps$ and a constant allowed to depend also on $\eta$.
\end{theorem}
Taking $h=1$ gives $\#(\B_A\cap[1,N])\ll N^{\thk+\eps}$. The first four exponents are
\[
 \theta_3=\frac14,\qquad \theta_4=\frac7{32},\qquad
 \theta_5=\frac3{16},\qquad \theta_6=\frac{29}{180}.
\]
In particular, under \BL\ the six-cube bound becomes $\mathcal E_6(N)\ll N^{1/4+\eps}$, compared with $N^{3/4+\eps}$ above. For eight fourth powers, an earlier bound of Kumchev \cite[Theorem 3]{Kum05} for the number of exceptions to solubility is $O(N^{47/48-\delta})$ for some $\delta>0$. In both cases $\B_A$ also counts integers for which representations exist but the asymptotic formula fails at the stated precision.

If $B\subseteq\B_A\cap[1,N]$ has unique $h$-term sums up to permutation, then $E_h(B)\le h!|B|^h$ and $|B|\ll N^{\thk/h+\eps}$. In particular a Sidon subset of the six-cube exceptional set has size $O(N^{1/8+\eps})$.

Section~\ref{sec:local} deduces Theorem~\ref{thm:H} from Theorem~\ref{thm:R}. Section~\ref{sec:inputs} gives the moment estimates. Sections~\ref{sec:large} and~\ref{sec:sharp} prove the upper bounds and sharpness assertions of Theorem~\ref{th:large}, respectively. The upper bounds enter the minor arc argument in Section~\ref{sec:minor}. Section~\ref{sec:major} completes the proof of Theorem~\ref{thm:R}. Section~\ref{sec:energy} bounds the exceptional set in terms of its additive energies. Section~\ref{sec:poly} supplies the polynomial moment used in Section~\ref{sec:polyapps} to prove Theorem~\ref{th:cubes} and Corollary~\ref{cor:prescribed}.

\section{Local conditions and a forced prime}\label{sec:local}
Throughout this section $s\ge2k$. For $(a,q)=1$ we have
\begin{equation}\label{eq:decay}
 |C(q,a)|\ll_{k,\eps} q^{-1/2+\eps}.
\end{equation}
Indeed the $k$th powers of units modulo $p^j$ for $p^j>q_p$ form the full inverse image of the corresponding set modulo $q_p$. This follows from cyclicity at odd primes and from the decomposition into sign and powers of $5$ at $2$ for $j\ge3$, with the smaller cases immediate. The fibres have equal sizes. Hence $C(p^j,a)=0$ for $p^j>q_p$ and $p\nmid a$. At primes $p\nmid 2k$ expand the indicator of the subgroup of $k$th powers in multiplicative characters and use the Gauss sum bound to obtain $C(p,a)\ll_k p^{-1/2}$. The Chinese remainder theorem gives \eqref{eq:decay} and the series for $\Sg_s$ converges absolutely.

Write $U_p$ for the image of the units modulo $q_p$ under the $k$th power map. At an odd prime this set has size $m=(p-1)/d$, where $d=(p-1,k)$, and its reduction modulo $p$ is injective. At $2$ the set is $\{1\}$. By \eqref{eq:decay}, multiplicativity and Fourier inversion,
\[
 \Sg_s(n)=\prod_p\frac{q_p}{|U_p|^s}
   \#\{(u_1,\dots,u_s)\in U_p^s:\ \textstyle\sum_i u_i\equiv n\bmod q_p\}.
\]
At $p\nmid2k$ the factor is $1+O_{k,s}(p^{1-s/2})$. Hence $\Sg_s(n)\gg_{k,s}1$ whenever the local conditions hold. This proves the assertion about $\Sg_s$ in \eqref{eq:density}.
\subsection*{A sumset observation}
In $\Z/q\Z$ suppose all differences of distinct members of $U$ are units. For nonempty $A,U$ one has
\[
                       |A+U|\ge\min(q,|A|+|U|-1).
\]
For completeness, induct on $|U|$. Suppose $|U|\ge2$ and $A$ is proper. Some translate $U+e$ meets $A$ without being contained in $A$, since otherwise $A$ would be invariant under translation by a unit difference. Put $A'=A\cup(U+e)$ and $U'=A\cap(U+e)$. Then $A'+U'\subseteq A+U+e$ and $|A'|+|U'|=|A|+|U|$. The assertion follows by induction, the singleton case being immediate.

\subsection*{Classification}
For $|U_p|=1$ the condition is precisely the corresponding part of $n\equiv s\bmod K(k)$. If $m=|U_p|\ge3$, then $p\ge5$ and
\[
     2d(m-1)=2(p-1)(1-1/m)\ge p,\qquad s(m-1)\ge p^{\nu_p+1}.
\]
Indeed $dp^{\nu_p}\mid k$. Iterating the observation shows that every residue is a sum of $s$ members of $U_p$.

If $m=2$, then $U_p=\{1,-1\}$ and $2k=(p-1)p^{\nu_p}u$ with $u$ odd. The $s$-fold sumset is
\[
 S_s(q_p)=\{-s,-s+2,\ldots,s\}\bmod q_p .
\]
It is the full group if $s+1\ge q_p$, which holds when $\nu_p=0$ or $u\ge3$. The only remaining possibility is exactly $\chi_k=1$. The prime $p$ in this case is unique, being the largest prime factor of $k$.

Consequently $n\ge2$ belongs to $\Ac_s$ exactly when
\[
  n\equiv s\pmod{K(k)},\qquad
  n\bmod p^{\nu+1}\in S_s(p^{\nu+1})\quad\text{if }\chi_k=1.
\]
For cubes, $K(3)=2$ and $q_3=9$. In the notation of the introduction this gives
\[
 \Ac_6=\{n\ge2:2\mid n,\ n\not\equiv\pm1\pmod9\},\qquad
 \Ac_7=\{n\ge2:2\nmid n,\ 9\nmid n\}.
\]

\begin{lemma}\label{lem:force}
Suppose $\chi_k=1$, let $p,\nu$ be as in Theorem~\ref{thm:H}, and put $q=p^{\nu+1}=2k+p^\nu$. If $s\in\{2k+1,2k+2\}$, $n\equiv s\bmod K(k)$ and $n\bmod q\notin S_s(q)$, then for $n>p^k+1$
\begin{equation}\label{eq:force}
             n-p^k\in\Ac_{s-1},\qquad R_s(n)=sR_{s-1}(n-p^k).
\end{equation}
\end{lemma}
\begin{proof}
We have $p\nmid K(k)$ and $k\ge\nu+1$, so $p^k\equiv1\bmod K(k)$ and $p^k\equiv0\bmod q$. The representative $z$ of $n\bmod q$ with $|z|\le(q-1)/2$ satisfies $|z|\le 2k$. Since $z$ is missing from $S_s(q)$, its parity is opposite to that of $s$. Hence $z$ lies in $S_{s-1}(q)$, proving the first claim.

Every representation of $n$ uses $p$. Conversely, no representation counted by $R_{s-1}(n-p^k)$ can contain $p$, since the other $s-2$ primes would then give $n\bmod q$ in $S_{s-2}(q)\subseteq S_s(q)$. Inserting $p$ in any of the $s$ positions proves the exact identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:H} assuming Theorem~\ref{thm:R}]
Take $s=2k+1+\chi_k$ and $n\equiv s\bmod K(k)$. If $n\in\Ac_s$, apply \eqref{eq:density} and \eqref{eq:main} with $A>s$. Otherwise $\chi_k=1$ and Lemma~\ref{lem:force} reduces the problem to $2k+1$ summands on their admissible classes. The same argument then applies to $n-p^k$.
\end{proof}

The exceptional classes can also be listed explicitly. If $s=2k+1$ or $2k+2$, the missing residues modulo $q$ are $s+2+2j$ for $0\le j<q-s-1$. Indeed the progression starting at $-s$ with step two runs once through all $q$ residues. For the first three exceptional degrees the missing residues, written symmetrically, are
\[
 \begin{array}{c|c|c|c|c}
 k&p&q& s=2k+1 & s=2k+2\\ \hline
 3&3&9&0&\varnothing\\
 9&3&27&0,\pm2,\pm4,\pm6&\pm1,\pm3,\pm5\\
 10&5&25&0,\pm2&\pm1
 \end{array}
\]
The first row recovers \eqref{eq:forced3} from Lemma~\ref{lem:force}.

More generally, when $s=2k+1$ the missing residues are precisely the even integers $z$ with $|z|\le p^\nu-3$, reduced modulo $q$. In these classes \eqref{eq:force} leaves $2k$ summands. By contrast, for $s=2k+2$ it gives an asymptotic formula of main term $s L_{s-1}(n-p^k)$ on every missing class.

For $k=3$, under \BL, the assertion $H(3)\le7$ is equivalent to the representability of every sufficiently large multiple of $18$ by six prime cubes, with repetitions allowed. Indeed a bound smaller than seven can be raised to seven terms by adjoining copies of $3^3$ after translating the target. A seven-term representation of $18u+27$ must include $3^3$. Conversely one can append $3^3$ to a six-term representation of $18u$, and Theorem~\ref{thm:R} covers the other odd classes.

\section{Critical and mixed moments}\label{sec:inputs}
Theorem~A of \cite{Voj} implies weak Bombieri--Lang over $\Q$. Indeed let $W/\Q$ be smooth, projective and geometrically integral of positive dimension with $K_W$ big. Take empty boundary, degree bound one, the big line bundle $K_W$ and parameter $1/2$. The normalised discriminant and the counting term vanish on rational points. Away from a proper closed subset we obtain
\[
        h_{K_W}(x)\le \tfrac12 h_{K_W}(x)+O(1).
\]
Write $mK_W\sim H+E$ with $H$ ample and $E$ effective by Kodaira's lemma. Off the support of $E$ this bounds $h_H$ from above. Northcott's theorem gives only finitely many such rational points, proving non-density. Equivalently one may use the empty-boundary case of \cite[Theorem C]{Voj}.

Davidson and Wooley \cite[Theorem 1.2]{DW} now bound the number of solutions of
\[
 \sum_{i=1}^k x_i^k=\sum_{i=1}^k y_i^k,\qquad
               1\le x_i,y_i\le X,\qquad x_i,y_i\in\Z
\]
by $O_{k,d}(X^{k+2/d})$ for every integer $d\ge2$. Taking $d>2/\eps$, restricting the tuples to primes and using orthogonality gives
\begin{equation}\label{eq:crit}
 F(\alpha)=X^{-1}\sum_{p\le X} e(\alpha p^k),\qquad
 \int_{\T}|F(\alpha)|^{2k}\dd\alpha\ll X^{-k+\eps},
 \qquad \T=\R/\Z .
\end{equation}
For the endpoint we need a version with arbitrary shifts. We first record a grid bound for later use.

Suppose $s\ge d$ and for every $d$-subset $J$ of the $s$ indices there is a nonzero polynomial $H_J$ of degree at most $B$ in the indicated coordinates, with $B\ge1$. For every finite nonempty $T\subset\Z$,
\begin{equation}\label{eq:grid}
 \#\{x\in T^s:H_J(x_J)=0\ \text{for every }J\}\ll_{s,B}|T|^{d-1}.
\end{equation}
Indeed all functions on this set are represented by polynomials by interpolation on $T^s$. Fix a monomial order. Reduce by the leading monomials of the $H_J$ and of the grid polynomials $\prod_{t\in T}(x_i-t)$. Each reduction replaces a monomial by smaller ones. A surviving monomial has all exponents below $|T|$ and at most $d-1$ exponents at least $B$. The number of these monomials bounds the dimension of the function space, giving \eqref{eq:grid}.

\begin{lemma}\label{lem:mixed}
Assume \BL. For any finitely supported complex sequence $c$ on $\Z$ and
$K_c(\alpha)=\sum_m c(m)e(-m\alpha)$, one has
\begin{equation}\label{eq:mixed}
 \int_\T |F|^{2k-2}|K_c|^2\dd\alpha
 \ll_{k,\eps} X^\eps\big(X^{1-k}\|c\|_2^2+X^{-k}\|c\|_1^2\big).
\end{equation}
\end{lemma}
\begin{proof}
By \cite[Lemma 4.1]{DW}, given signs $\sigma_i$ there is a nonzero polynomial $H$ in $k$ variables for which
\[
 \#\{x\in[1,X]^k\cap\Z^k:\textstyle\sum_{i=1}^k\sigma_i x_i^k=a,\ H(x)\ne0\}
        \ll_{k,\eps} X^\eps
\]
uniformly in $a$. Choose the auxiliary degree in that lemma larger than $2/\eps$.

Multiply the integral by $X^{2k-2}$, apply orthogonality, take absolute values and enlarge the prime ranges to all integers in $[1,X]$. We obtain the equation
\[
         \sum_{i=1}^{k-1}x_i^k-\sum_{i=k}^{2k-2}x_i^k=m-m'
\]
with weight $|c(m)c(m')|$. Apply the preceding bound to every $k$-subset of the coordinates with its own signs. If some corresponding polynomial is nonzero at the tuple, fix $m,m'$ and the other $k-2$ coordinates. The contribution is $O(X^{k-2+\eps}\|c\|_1^2)$. By \eqref{eq:grid} there are only $O_{k,\eps}(X^{k-1})$ remaining tuples before imposing the constraint on $m-m'$. Each fixes this difference, so Cauchy's inequality bounds its total weight by $\|c\|_2^2$. Dividing by $X^{2k-2}$ proves \eqref{eq:mixed}.
\end{proof}

\section{Large values of prime sums}\label{sec:large}
In this section we prove the upper bounds in Theorem~\ref{th:large}. Write
\[
 f_Y(\alpha)=Y^{-1}\sum_{Y<m\le2Y}e(\alpha m^k),\qquad
 g_Y(\alpha)=Y^{-1}\sum_{Y<p\le2Y}e(\alpha p^k).
\]
The first sum is over integers. In the second, $g_Y(\alpha)=g_Y(\alpha;1)$. We shall use the coprimality of distinct primes before applying a bound for the integer sum.

\subsection*{The complete sums}
Put
\[
 A(q,a)=q^{-1}\sum_{x\bmod q} e(ax^k/q),\qquad
 B(q,a)=\sum_{d=1}^{\infty}\frac{\mu(d)}{d^2} A(q,ad^k)^2 .
\]
For $(a,q)=1$ we have
\begin{equation}\label{eq:comp}
 |A(q,a)|\ll_{k,\eps} q^{-1/k+\eps},\qquad
 |B(q,a)|\ll_{k,\eps} q^{-1+\eps}.
\end{equation}
At a prime $p$ the Gauss sum estimate gives $A(p,a)\ll_k p^{-1/2}$. For $p^j>q_p$ and $p\nmid a$, the unit contribution vanishes by Section~\ref{sec:local}, giving
\[
 A(p^j,a)=p^{-1} A(p^j,ap^k)=p^{-1}A(p^{\max(j-k,0)},a).
\]
This proves the first bound by iteration and the Chinese remainder theorem, with the finitely many small powers of primes dividing $2k$ absorbed in the constant. For $p^j\Vert q$ let $a_p$ be $a$ times the inverse of $q/p^j$ modulo $p^j$. Factoring $B$ gives
\[
 B(q,a)=\prod_{p\nmid q}(1-p^{-2})
 \prod_{p^j\Vert q}\big(A(p^j,a_p)^2-p^{-2}A(p^j,a_p p^k)^2\big).
\]
Indeed the part of $d$ coprime to $p$ is absorbed by a change of variable in the complete sum at $p$. Each factor in the second product vanishes for $p^j>q_p$ and is $O_k(p^{-1})$ for $j=1$. This gives the second bound in \eqref{eq:comp}.

\subsection*{The kernel for coprime pairs}
Let $\M(Y,Q)$ be the union on $\T$ of the arcs $|\alpha-a/q|\le Q/(qY^k)$ with $q\le Q$ and $(a,q)=1$. Set
\[
 W(t)=\int_1^2 e(tu^k)\dd u,\qquad
 \Phi_Y(\alpha)=Y^{-2}\!\!\sum_{\substack{Y<m,n\le2Y\\(m,n)=1}}
                       e(\alpha(m^k+n^k)).
\]
\begin{lemma}\label{lem:kernel}
If there is a reduced fraction $a/q$ with $\alpha=a/q+t/Y^k$ and $q(1+|t|)\le Y^{k/2}/4$, then
\[
               \Phi_Y(\alpha)=B(q,a)W(t)^2+O_{k,\eps}(Y^{-2\ta+\eps}).
\]
Otherwise $\Phi_Y(\alpha)\ll_{k,\eps}Y^{-2\ta+\eps}$.
\end{lemma}
\begin{proof}
First consider $f_U(\gamma)$ for $U\ge2$. Outside $\M(U,U^{k\ta})$ it is $O(U^{-\ta+\eps})$ by \cite[Lemma 2.1]{KW}. Inside these disjoint arcs write $\gamma=b/r+t/U^k$. Summation in residue classes modulo $r$ gives
\[
 f_U(\gamma)=A(r,b)W(t)+O(r(1+|t|)/U).
\]
Indeed the total variation of $e(tu^k)$ on $[1,2]$ is $O_k(|t|)$. Since $W(t)\ll_k(1+|t|)^{-1}$, the cross term on squaring is
$\ll U^{-1}r^{1-1/k+\eps}\ll U^{-1+(k-1)\ta+\eps}$.
The square of the error is $\ll U^{-2+2k\ta}$. As $(k+1)\ta\le1$, both are $O(U^{-2\ta+\eps})$.

M\"obius inversion gives
\[
 \Phi_Y(\alpha)=\sum_{d\le Y^{2\ta}}\frac{\mu(d)}{d^2}
                    f_{Y/d}(d^k\alpha)^2+O(Y^{-2\ta}).
\]
The accumulated square-approximation errors are $O(Y^{-2\ta+\eps})$ since $\sum d^{-2+2\ta}<\infty$. For $U=Y/d$ an arc at $b/r$ lifts to
\[
 \alpha=a/q+t/Y^k,\qquad b/r\equiv d^k a/q\bmod 1,\qquad
 r=q/(q,d^k).
\]
If $q(1+|t|)>Y^{k/2}/4$, the contribution of this main term is
\[
 \ll Y^\eps d^{-2}r^{-2/k}(1+|t|)^{-2}
 \ll Y^\eps(q(1+|t|))^{-2/k}\ll Y^{-1+\eps}.
\]
Summing costs $O(Y^{-2\ta+\eps})$ since $4\ta\le1$.

There is at most one reduced fraction satisfying $q(1+|t|)\le Y^{k/2}/4$, by the spacing of fractions. If it exists, insert all its missing terms with $d\le Y^{2\ta}$, even if it did not occur in the sum. Indeed $r(1+|t|)\le U^{k\ta}$ would place $d^k\alpha$ in the corresponding arc with parameter $t$. Thus for a missing term $r(1+|t|)>U^{k\ta}$, so $|A(r,b)W(t)|^2\ll U^{-2\ta+\eps}$. This costs the same total error as before. Extending the remaining $d$-sum to infinity costs $O(Y^{-2\ta})$ and gives $B(q,a)W(t)^2$.
\end{proof}

\subsection*{Proof of the upper bounds in Theorem~\ref{th:large}}
For $t\ge1$ set
\[
 \mathcal D(t)=\exp\left(\frac{\log(2t)}{\log(2+\log(2t))}\right).
\]
We shall obtain the bounds with $\lambda^{-\eps}$ replaced by $\mathcal D(1/\lambda)^{O_k(1)}$. For $Q\ge2$ the product formula in \eqref{eq:comp} gives
\begin{equation}\label{eq:minorloss}
       \max_{q\le Q,\ (a,q)=1}q|B(q,a)|\ll_k\mathcal D(Q)^{O_k(1)}.
\end{equation}
Indeed the local factors after multiplication by the prime powers are bounded in terms of $k$, and a modulus with $j$ distinct prime factors is at least $j!$.

Let $E=\{\alpha:|g_Y(\alpha;a)|\ge\lambda\}$, where $\lambda\ge Y^{-\ta/2+\xi}$. In the square of the prime sum the equal pairs contribute $O(Y^{-1})=o(\lambda^2)$. Multiply the off-diagonal sum by a phase $b(\alpha)$ of modulus one making it nonnegative on $E$. By Cauchy's inequality over distinct prime pairs and extension of the resulting squares to coprime integer pairs,
\begin{align*}
 \lambda^4|E|^2
 &\ll Y^{-2}\!\!\sum_{\substack{Y<m,n\le2Y\\(m,n)=1}}
    \left|\int_E b(\alpha)e(\alpha(m^k+n^k))\dd\alpha\right|^2\\
 &\le\int_{E^2} |\Phi_Y(\alpha-\beta)|\dd\alpha\dd\beta .
\end{align*}
Take the initial $\eps$ sufficiently small in terms of $\xi$. The error in Lemma~\ref{lem:kernel} is absorbed on the left since $\lambda^4\ge Y^{-2\ta+4\xi}$. Put $Q=C_k\lambda^{-6}$, with $C_k$ a sufficiently large constant. Since at most one reduced fraction occurs at a point, the part of the kernel with $q>Q$ is $O_k(Q^{-5/6})$ by \eqref{eq:comp}. We can therefore absorb this part too. By \eqref{eq:minorloss} and the decay of $W$, the remaining kernel is bounded in modulus by $\mathcal D(Q)^{O_k(1)}$ times
\[
 G(\gamma)=\sum_{q\le Q}q^{-1}\sum_{a\bmod q}\sum_{j\in\Z}
         (1+Y^{2k}(\gamma-a/q+j)^2)^{-1}.
\]
Including all numerators gives
\[
 \widehat G(m)=\pi Y^{-k}\exp(-2\pi |m|/Y^k)
                   \sum_{\substack{q\le Q\\q\mid m}}1 .
\]
The zero frequency contributes $O_k(\mathcal D(Q)^{O_k(1)}Y^{-k}Q|E|^2)=o(\lambda^4|E|^2)$, since $5\ta<k$.

For any integer $h\ge2$, expand the $h$th power of the divisor sum and group the moduli by their least common multiple $\ell$. Writing $d_j(n)$ for the number of ordered $j$-factorisations of $n$ into positive integers, we obtain
\begin{equation}\label{eq:divisor}
 \sum_{m\ne0}|\widehat G(m)|^h
 \le \pi^h Y^{-k(h-1)}\sum_{\ell\le Q^h}\frac{d_2(\ell)^h}{\ell}
 \le \pi^h Y^{-k(h-1)}(1+h\log Q)^{2^h}.
\end{equation}
The first inequality in \eqref{eq:divisor} uses $\sum_{m\ne0,\,\ell\mid m}\exp(-2\pi h|m|/Y^k)\le Y^k/(\pi h\ell)$. For the second, $d_2(n)^h\le d_{2^h}(n)$. On $p^a$ the choices $0\le e_i\le a$ for $1\le i\le h$ are recovered from the multiplicities of the subsets $\{i:e_i\ge j\}$ for $1\le j\le a$. These multiplicities sum to $a$. Summing $d_{2^h}(\ell)/\ell$ by opening the factorisations proves the bound.

Choose $h=\max(2,\lfloor\frac12\log(2+\log Q)\rfloor)$. Then
$(1+h\log Q)^{2^h/h}\ll\mathcal D(Q)^{O(1)}$. H\"older's inequality, \eqref{eq:divisor}, Parseval and $|\widehat{\1_E}|\le|E|$ give
\begin{align*}
 \lambda^4|E|^2
 &\ll_{k,\xi} \mathcal D(Q)^{O_k(1)}
         Y^{-k(1-1/h)}
      \left(\sum_m |\widehat{\1_E}(m)|^{2h/(h-1)}\right)^{1-1/h}\\
 &\ll_{k,\xi} \mathcal D(Q)^{O_k(1)} Y^{-k(1-1/h)} |E|^{1+1/h}.
\end{align*}
As $\lambda^{-4/(h-1)}\ll_k\mathcal D(1/\lambda)^{O(1)}$, this yields
\[
               |E|\ll_{k,\xi}Y^{-k}\lambda^{-4}
                           \mathcal D(1/\lambda)^{O_k(1)}.
\]
In particular \eqref{eq:large} follows.

For the initial interval write $Y=2^{-j}X$, $j\ge1$, and $u=Y/X$. The blocks with $Y<\lambda X/8$ together contribute at most $\lambda X/4$ to the unnormalised sum. There are $O(L)$ remaining blocks, $L=\log(2/\lambda)$. On the level set of $F_X$ some remaining block has $|g_Y(\alpha;a)|\ge c\lambda/(uL)$, for an absolute $c>0$. This threshold exceeds $Y^{-\ta/2+\xi/2}$ for all large $X$, since $X^{\xi/2}/L\to\infty$ and $u\le1$. Summing the dyadic estimate gives
\[
 \ll_{k,\xi} X^{-k}\lambda^{-4}\mathcal D(1/\lambda)^{O_k(1)}
             L^4\sum_{u\ge\lambda/8}u^{4-k}
 \ll_{k,\xi} X^{-k}\lambda^{-\max(k,4)}\mathcal D(1/\lambda)^{O_k(1)}.
\]
Here fixed powers of $L$ are absorbed by the displayed loss. This proves \eqref{eq:largeinit}. We now show that the two exponents cannot be reduced.

\section{Sharpness of the large-value estimates}\label{sec:sharp}
We complete the proof of Theorem~\ref{th:large}. Rational translates of the unweighted prime sum give the lower bound for the dyadic exponent and the logarithmic loss in \eqref{eq:endpoint}. For the initial interval we also use coefficients supported on a short initial segment.

\subsection*{The two exponents}
Put $g(\alpha)=g_X(\alpha;1)$, $\sigma=\ta/2-\xi$, $Q=X^\sigma$ and $\lambda_0=X^{-\sigma}$.
For $q\le Q$ every prime in the sum is a unit modulo $q$. Averaging $g(\beta+a u^k/q)$ over units $u$ therefore gives $C(q,a) g(\beta)$. Since multiplication by $u^k$ permutes the reduced numerators, Jensen's inequality gives, for $j=2,4$,
\begin{equation}\label{eq:jensen}
 \sum_{a\bmod q}^{*}|g(\beta+a/q)|^j
 \ge |g(\beta)|^j\sum_{a\bmod q}^{*}|C(q,a)|^j .
\end{equation}
For $|\beta|\le c_k X^{-k}$ with $c_k$ small, the prime number theorem gives $|g(\beta)|\gg_k 1/\log X$. The translated arcs for distinct reduced fractions of denominator at most $Q$ are disjoint.

For primes $p\equiv1\pmod k$, orthogonality gives
$\sum_{a\bmod p}^{*}|C(p,a)|^2=pk/(p-1)-1\ge k-1$.
Let $\Omega$ be the union of the arcs with such prime denominators in $(Q/2,Q]$. By \eqref{eq:jensen} and the prime number theorem in progressions,
\[
 \int_\Omega |g|^2\dd\alpha\gg_k
 \frac{X^{-k}Q}{(\log Q)(\log X)^2}.
\]
If \eqref{eq:large} held with any fixed exponent $2<r<4$ in place of $4+\eps$, integrating the distribution bound above $\lambda_0$ on $\Omega$ would give
\[
 \int_\Omega |g|^2\dd\alpha
 \ll \lambda_0^2|\Omega|+X^{-2k/r}|\Omega|^{1-2/r}
 \ll X^{-k}(1+Q^{2-4/r}),
\]
a contradiction since $2-4/r<1$. Here the estimate follows by integrating $2t\min(|\Omega|,C X^{-k}t^{-r})$. This also excludes all smaller exponents. The same proof with coefficients supported on $(X/2,X]$ applies to the initial interval, using $X$ as normalising factor throughout.

To see the additional constraint on the initial interval, let $\lambda=X^{-b}$ with $0<b<\ta/2-\xi$. Taking coefficients supported on primes up to $P=C\lambda X\log X$, and equal to one there, gives $|F_X(\alpha;a)|\ge\lambda$ on $|\alpha|\le c_kP^{-k}$ for large fixed $C$. This follows from the prime number theorem. Its level set has measure $\gg X^{-k}\lambda^{-k}(\log X)^{-k}$. No exponent below $k$ suffices on the initial interval.

\subsection*{Loss at the dyadic endpoint}
Suppose $k\ge4$ and put $b_k(q)=\sum_{a\bmod q}^{*}|C(q,a)|^4$. This function is multiplicative, and $b_k(p)\ll_k1/p$ by the Gauss sum bound. We shall prove
\begin{equation}\label{eq:mertens}
             \sum_{p\le z} b_k(p)\ge 6\log\log z-O_k(1).
\end{equation}
First we deduce \eqref{eq:endpoint}. For sufficiently small fixed $\theta>0$ the product
$P=\prod_{p\le Q^\theta}(1+b_k(p))$ is $\gg_{k,\theta}(\log Q)^6$. On expansion the terms with $q>Q$ contribute at most
\[
 \frac{P}{\log Q}\sum_{p\le Q^\theta}
             \frac{b_k(p)\log p}{1+b_k(p)}\ll_k\theta P,
\]
by inserting the factor $\log q/\log Q$ and expanding $\log q$ over its prime divisors. Thus $\sum_{q\le Q}b_k(q)\gg_k(\log Q)^6$. Integrate \eqref{eq:jensen} with $j=4$ over $|\beta|\le c_k X^{-k}$ and sum over $q\le Q$. Discarding levels below $\lambda_0$ on these arcs costs $O(X^{-k}Q^2\lambda_0^4)$. We obtain
\[
 \int_{|g|\ge\lambda_0}|g|^4\dd\alpha
          \gg_{k,\xi} X^{-k}(\log X)^2 .
\]
The left side is at most $X^{-k}(1+4\log(1/\lambda_0))$ times the supremum in \eqref{eq:endpoint}, by integration of the distribution function. This proves the claimed logarithmic lower bound.

\subsection*{Local fourth moments}
For $p\equiv1\pmod k$, the second-moment identity above gives $b_k(p)\ge (k-1)^2/(p-1)$ by Cauchy's inequality. For $k\ge6$ this proves \eqref{eq:mertens} by Mertens' theorem in arithmetic progressions, since $(k-1)^2/\varphi(k)\ge6$.

For $k=4,5$ and $p\equiv1\pmod k$ write
\[
 S(a)=p^{-1/2}\sum_{x\bmod p}e(ax^k/p),\qquad
 b_k(p)=p^{-1}\mathbb E_a |S(a)|^4+O_k(p^{-3/2}),
\]
where $\mathbb E_a$ denotes averaging over units modulo $p$. The second formula follows by removing $x=0$ and using $S(a)\ll_k1$. Fix a character $\chi$ of order $k$, put $z=\overline{\chi(a)}$, and write
$\gamma(\chi)=p^{-1/2}\sum_{x\bmod p}\chi(x)e(x/p)$.
Then $S(a)=\sum_{j=1}^{k-1}\gamma(\chi^j)z^j$.

For $k=4$ and $p\equiv1\pmod8$ this becomes
$uz+vz^2+\bar u z^{-1}$ with $|u|=1$ and $v=\pm1$, since $\chi(-1)=1$. In the square the constant coefficient is $3$ and the coefficients of $z,z^{-1}$ both have modulus $2$. Thus $\mathbb E_a |S(a)|^4\ge17$ by Parseval on the fourth roots of unity. For $p\equiv5\pmod8$ the Cauchy bound gives $b_4(p)\ge9/(p-1)$. These two classes alone give a coefficient $(17+9)/4=13/2$ in \eqref{eq:mertens}.

For $k=5$, the sum is $uz+vz^2+\bar v z^{-2}+\bar u z^{-1}$, with $u=\gamma(\chi)$, $v=\gamma(\chi^2)$. Squaring and applying Parseval on the fifth roots of unity yields
\begin{align*}
 \mathbb E_a|S(a)|^4
 &=16+2|2v\bar u+\bar v^2|^2+2|u^2+2\bar u\bar v|^2\\
 &=36+16\Re(u^2/v)\Re(v^2u).
\end{align*}
By the Gauss--Jacobi identity, $u^2/v$ and $v^2u$ are the normalised Jacobi sums $J(\chi,\chi)/\sqrt p$ and $J(\chi^2,\chi^2)/\sqrt p$.

We use the equidistribution theorem of Fit\'e, Gonz\'alez and Lario \cite[Remark 3.4, Theorem 3.14 and its proof]{FGL} for their pair $(\ell,k)=(5,1)$. The pair is non-degenerate since $5\equiv2\pmod3$. In their notation $M_1=\{1,2\}$ and $W_1=\{1\}$. Over $\Q(\zeta_5)$ the two Jacobi coordinates indexed by $1,2$ are Haar equidistributed on $\mathrm U(1)^2$ as prime ideals vary in order of norm. A common sign convention for the Jacobi sums does not change the product of the real parts. Prime ideals of residue degree greater than one contribute $O(\sqrt z)$ ideals of norm at most $z$. Each rational prime $p\equiv1\pmod5$ has four degree-one primes above it, and replacing $\chi$ by another character of order five only permutes or conjugates the two coordinates. The product of their real parts therefore has mean zero over these rational primes. Partial summation gives
\[
 \sum_{p\le z,\ p\equiv1\bmod5} b_5(p)
      =(9+o(1))\log\log z ,
\]
which suffices for \eqref{eq:mertens}. This finishes the proof of Theorem~\ref{th:large}.

\section{The minor arcs}\label{sec:minor}
Let $\M=\M(X,X^{\ta})$, $\m=\T\setminus\M$, and put
\[
 \rho=\begin{cases}1/14&k=3,\\ \ta/3&k\ge4,\end{cases}
 \qquad \nu=\min(\rho,\ta/k),\qquad D=\max(k,4).
\]
Here $F$ is the full prime sum from \eqref{eq:crit}. We first record the two estimates
\begin{align}
 \sup_{\m}|F|&\ll X^{-\nu+\eps},\label{eq:sup}\\
 |\{\alpha: |F(\alpha)|\ge\lambda\}|&\ll X^{-k+\eps}\lambda^{-D}
 \qquad(\lambda\ge X^{-\ta/2+\xi}).\label{eq:full}
\end{align}
To see \eqref{eq:sup}, decompose $(0,X]$ dyadically into $(Y,2Y]$ and write $u=Y/X$. For $k\ge4$ use \cite[Lemma 2.2]{KW} with parameter $Y^{2\rho}$. For cubes use Kumchev \cite[Theorem 3]{Kum} with a Dirichlet approximant of denominator at most $Y^{(k^2-2k\rho)/(2k-1)}$. In either case, if the term $Y^{-\rho+\eps}$ does not suffice, we have a bound $\ll Y^\eps(q+Y^k|q\alpha-a|)^{-1/2}$ for some reduced $a/q$. On $\m$ the denominator expression is at least $u^k X^\ta$. Each interval therefore contributes to $F$ at most
\[
 \ll X^\eps\big(u^{1-\rho}X^{-\rho}
        +\min(u,u^{1-k/2}X^{-\ta/2})\big).
\]
Split at $u=X^{-\ta/k}$ and sum. Endpoint conventions in the dyadic estimates cost $O(X^{-1}\log X)$.

Estimate \eqref{eq:full} follows immediately from \eqref{eq:largeinit} since $\lambda^{-\eps}\le X^\eps$ in the indicated range.

Put
\[
 \mathcal L=\{\alpha\in\m: |F(\alpha)|\le X^{-\ta/2+\xi}\},
 \qquad 0<\xi<\ta/2.
\]
Summing \eqref{eq:full} on the remaining minor arcs over dyadic levels up to the bound in \eqref{eq:sup}, we find
\begin{equation}\label{eq:high}
 \int_{\m\setminus\mathcal L}|F|^{2k}\dd\alpha
 \ll X^{-k-(2k-D)\nu+\eps}\ll X^{-k-\ta/2+\eps}.
\end{equation}
Indeed $(2k-D)\nu=1/7$ for $k=3$ and equals $\ta$ for $k\ge4$. On $\mathcal L$ take out one factor of $F$ and use \eqref{eq:crit}. As $\xi$ can be arbitrarily small, under \BL\ this proves
\begin{equation}\label{eq:minor}
 \int_{\m}|F|^s\dd\alpha\ll X^{-k-\ta/2+\eps}\qquad(s\ge2k+1).
\end{equation}

\section{The main term and distinct primes}\label{sec:major}
Throughout this section $X^k/2<n\le X^k$ and $s\ge2k$. Put
\[
 V_X(t)=\int_{2/X}^1 e(tu^k)\frac{\dd u}{\log(Xu)}.
\]
The first derivative test on $u\ge |t|^{-1/k}$ with a decreasing weight and the trivial bound on the remaining part give $V_X(t)\ll_k(1+|t|)^{-1/k}$. In particular \eqref{eq:decay} yields
\begin{equation}\label{eq:tails}
 \sum_{q\ge1}\sum_{a\bmod q}^*
  \int_\R (q(1+|t|))^{1/2}|C(q,a)V_X(t)|^s\dd t\ll_{k,s}1 .
\end{equation}
The exponent $1/2$ ensures convergence also at $s=2k$. The same holds without the weight for the $(s-1)$st power.

Substitution of $y=X^k u^k$ gives $V_X(t)=X^{-1}\int_{2^k}^{X^k} w(y)e(ty/X^k)\dd y$. Fourier inversion now gives
\[
     \int_\R V_X(t)^s e(-nt/X^k)\dd t=X^{k-s}\J_s(n).
\]
The upper cutoff is redundant in the convolution since $n\le X^k$. On scaling $y_i=nz_i$ one has $\log n/\log(nz_i)\ll_\delta z_i^{-\delta}$ for $2^k/n\le z_i\le1$ and $0<\delta<1/k$. Dominated convergence on $\sum z_i=1$ and the Dirichlet integral prove the second part of \eqref{eq:density}.

\subsection*{Primes in progressions}
The extended Riemann hypothesis of \cite{ERH} for cyclotomic fields implies GRH for primitive Dirichlet $L$-functions by the factorisation of the Dedekind zeta function. The standard explicit formula then yields, for $(b,q)=1$ and $y\ge2$,
\begin{equation}\label{eq:grh}
 \pi(y;q,b)=\frac{1}{\varphi(q)}\int_2^y\frac{\dd u}{\log u}
           +O(y^{1/2}\log^2(2qy)).
\end{equation}
Indeed the sum of $1/|\rho|$ over nontrivial zeros of a primitive character up to height $y$ is $O(\log^2(2qy))$ by zero counting. Truncating the explicit formula at height comparable to $y$, removing prime powers and primes dividing $q$, then averaging characters and applying partial summation gives \eqref{eq:grh}. See also \cite[Chapter 5]{IK}. Only the power-saving major arc calculation uses \eqref{eq:grh}.

\begin{lemma}\label{lem:major}
For every fixed $A>0$,
\[
 X^s\int_{\M} F(\alpha)^s e(-n\alpha)\dd\alpha
     =L_s(n)+O_{k,s,A}(X^{s-k}(\log X)^{-A}).
\]
Under Dirichlet GRH the error is $O_{k,s,\eps}(X^{s-k-\ta/2+\eps})$.
\end{lemma}
\begin{proof}
Write $Q=X^{\ta}$, $\alpha=a/q+tX^{-k}$ on $\M$, so $q\le Q$ and $q|t|\le Q$. Under GRH, by \eqref{eq:grh} and partial summation over the unit residue classes,
\begin{equation}\label{eq:approx}
 F(\alpha)=C(q,a)V_X(t)+O(X^{-1/2+\eps}q(1+|t|))
          =C(q,a)V_X(t)+O(X^{-1/2+\eps}Q).
\end{equation}
The primes dividing $q$ are absorbed in the error. Put $E=X^{-1/2+\eps}Q$. By \eqref{eq:decay} the absolute $(s-1)$st power of the model is integrable after summation over reduced fractions. Thus in the $s$th power integral the error in \eqref{eq:approx} costs
\[
 \ll X^{-k}(E+Q^2 E^s)\ll X^{-k-\ta/2+\eps},
\]
since $s\ge6$ and $\ta\le1/4$, with a smaller initial $\eps$ if needed. Extending the main term costs $O(X^{-k}Q^{-1/2})$ by \eqref{eq:tails}. Multiplying through by $X^s$ proves the power-saving formula.

Without GRH let $P=(\log X)^B$ with $B$ large in terms of the desired saving. On $\M(X,P)$ the Siegel--Walfisz theorem gives \eqref{eq:approx} with an error $O_{B,L}((\log X)^{-L})$ for every $L$. One may discard primes below $X^{1/2}$ before applying the theorem and then restore the initial part of the integral. The same calculation with $Q$ replaced by $P$ gives an adequate error on these arcs. It remains to prune $\M\setminus\M(X,P)$.
For dyadic $Y\ge X^{3/4}$ apply \cite[Theorem 2]{Kum} with parameter $2Q$ to obtain, for any small fixed $\zeta>0$,
\[
 |g_Y(\alpha)|\ll (\log X)^{C_0}q^{-1/2+\zeta}
                   (1+(Y/X)^k|t|)^{-1/2}.
\]
Here $2Q\ll Y^{1/3}$, so the additional normalised term $Q^{1/2}Y^{-9/20+\zeta}$ in that theorem is absorbed. Summing with weights $Y/X$ and discarding the smallest intervals trivially gives
\[
 |F(\alpha)|\ll X^{-1/4}+(\log X)^{C_0}q^{-1/2+\zeta}(1+|t|)^{-1/k}.
\]
As above the $s$th power has integral over the discarded arcs
$\ll X^{-k}(Q^2X^{-s/4}+P^{-1/2}(\log X)^{sC_0})$ for sufficiently small $\zeta$. This suffices by choosing $B$ and then $L$.

\end{proof}

\subsection*{Coincidences and prescribed primes}
By orthogonality, $X^s\int_\T F(\alpha)^s e(-n\alpha)\dd\alpha$ counts ordered representations allowing repetitions. For a fixed pair of equal primes their contribution is bounded by
\[
 X^{s-1}\int_\T |F(2\alpha)|\,|F(\alpha)|^{s-2}\dd\alpha
 \ll\begin{cases} X^{s-1-k+\eps}&s\ge 2k+1,\\
                  X^{k-1/2+\eps}&s=2k .
 \end{cases}
\]
Indeed discard extra factors using $|F|\le1$ and apply H\"older with \eqref{eq:crit} to at most $2k$ factors. The same bounds hold for a prescribed prime in a specified position, using $X^{s-1}\int_\T |F|^{s-1}\dd\alpha$. In conjunction with \eqref{eq:minor} and Lemma~\ref{lem:major} this proves Theorem~\ref{thm:R}. At $s=2k$ the same reasoning with \eqref{eq:high} leaves
\begin{equation}\label{eq:remain}
 R_{2k}(n)-L_{2k}(n)
       =X^{2k}\int_{\mathcal L} F(\alpha)^{2k} e(-n\alpha)\dd\alpha
               + O_{k,A,\xi}(X^k(\log X)^{-A}),
\end{equation}
with error $O_{k,\xi,\eps}(X^{k-\ta/2+\eps})$ under Dirichlet GRH.

\section{The exceptional set at the critical moment}\label{sec:energy}
\begin{proof}[Proof of Theorem~\ref{th:energy}]
First suppose that $b$ is supported on $X^k/2<n\le X^k$. Put $Z=Z(b)$ and
\[
 T=(\log X)^{-A}\quad\text{or}\quad T=X^{-k\eta}
\]
in the two cases of the theorem. In \eqref{eq:remain} use a logarithmic exponent greater than $A$ in the first case. In the second case $k\eta<\ta/2$. Thus for every $n$ in the support and $X$ large,
\[
 \left|\int_{\mathcal L} F(\alpha)^{2k}e(-n\alpha)\dd\alpha\right|\gg X^{-k}T .
\]
Choose phases $|\omega_n|=1$ making these integrals nonnegative after rotation. Set $K=K_{\omega b}$. By H\"older's inequality,
\[
 X^{-k}TZ\ll\left|\int_{\mathcal L}F^{2k}K\dd\alpha\right|
 \le\left(\int_\T|F|^{2k}\dd\alpha\right)^{1-1/(2h)}
        \left(\int_{\mathcal L}|F|^{2k}|K|^{2h}\dd\alpha\right)^{1/(2h)} .
\]
With \eqref{eq:crit} this gives
\begin{equation}\label{eq:lower}
 X^{-k-\eps}T^{2h} Z^{2h}\ll
                       \int_{\mathcal L}|F|^{2k}|K|^{2h}\dd\alpha .
\end{equation}
The coefficients $c$ of $K^h$ satisfy $|c|\le b^{*h}$, so $\|c\|_2^2\le E_h(b)$ and $\|c\|_1\le Z^h$. Removing two factors of $F$ on $\mathcal L$ and applying \eqref{eq:mixed} gives
\begin{align*}
 \int_{\mathcal L}|F|^{2k}|K|^{2h}\dd\alpha
 &\le X^{-\ta+2\xi}\int_\T|F|^{2k-2}|K^h|^2\dd\alpha\\
 &\ll X^{-\ta+2\xi+\eps}\big(X^{1-k}E_h(b)+X^{-k}Z^{2h}\big).
\end{align*}
Since $2hk\eta<\ta$ in the power case, the last term is absorbed by \eqref{eq:lower} for sufficiently small $\xi,\eps$ in both cases. As $\xi$ can be arbitrarily small, this yields
\[
                   Z^{2h}\ll X^{1-\ta+\eps}T^{-2h} E_h(b).
\]
Finally select a dyadic block of largest mass in $[1,N]$. It has mass $\gg Z(b)/\log(2N)$ and its energy is at most $E_h(b)$ by nonnegativity. On bounded blocks the conclusion follows by Cauchy's inequality. Absorbing the logarithms into $N^\eps$ completes the proof.
\end{proof}

\begin{corollary}\label{cor:almost}
Assume \BL. For every $k\ge3$ all but $O_{k,\eps}(N^{\thk+\eps})$ positive integers $n\le N$ with $n\equiv 2k+1\bmod K(k)$ are sums of $2k+1$ distinct prime $k$th powers. For $\chi_k=0$ there are only boundedly many exceptions.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:R} applies to all sufficiently large $n\in\Ac_{2k+1}$. In the missing classes apply Lemma~\ref{lem:force} and Theorem~\ref{th:energy} with $h=1$ to $n-p^k$. The positivity follows from \eqref{eq:density}.
\end{proof}

\section{A polynomial moment via integral translates}\label{sec:poly}
Consider $P\in\Z[x]$ of degree $d\ge1$. The following estimate counts its values with multiplicity.
\begin{proposition}\label{prop:crit}
Assume \BL. For every $T\subset[1,M]\cap\Z$ and $\eps>0$,
\begin{equation}\label{eq:pcrit}
 \int_\T\left|\sum_{t\in T} e(\alpha P(t))\right|^{2d}\dd\alpha
 \ll_{P,\eps} M^\eps |T|^d .
\end{equation}
\end{proposition}
For $P(t)=at^d+b$ with $a\ne0$ this follows from the homogeneous argument of Davidson and Wooley \cite{DW} and \eqref{eq:grid}. We treat the lower-degree terms before applying the same grid argument.

\subsection*{A uniform bound on the fibres}
The next lemma extends \cite[Lemma 4.1]{DW} from homogeneous diagonal forms to signed sums of values of $P$. The geometric input is the uniformity theorem \cite[Proposition 2.1]{DW}.

\begin{lemma}\label{lem:fibre}
Assume \BL. Let $d\ge3$, $P\in\Z[x]$ of degree $d$, $\sigma_i\in\{1,-1\}$ and
$G(x)=\sum_{i=1}^d\sigma_i P(x_i)$. For every integer $r\ge3$ there is a nonzero polynomial $H_G\in\Q[x_1,\ldots,x_d]$ such that uniformly in $a\in\Q$,
\begin{equation}\label{eq:fibre}
 \#\{x\in[-M,M]^d\cap\Z^d:G(x)=a,\ H_G(x)\ne0\}
 \ll_{P,r} M^{2/r}\qquad(M\ge 1).
\end{equation}
\end{lemma}
\begin{proof}
Write $G=\sum_{j=0}^d G_j$ in homogeneous parts and put $l=rd-2$. The projective hypersurface $G_d=0$ is smooth. Choose columns $b_i\in\Z^d$, $1\le i\le l$, such that any $d$ are independent and the projective span of any fewer meets $G_d=0$ transversally, avoiding it for a single column. These are finitely many nonempty open conditions on the matrix. For each condition separately one may use coordinate vectors because $G_d$ is diagonal with all coefficients nonzero. The intersection has a rational point and we clear denominators.

Put $L(u)=\sum_{i=1}^l b_i u_i^r$. Over parameters $(c,a)\in\mathbb A^{d+1}$ consider the hypersurface in $\mathbb P^l$ with coordinates $[u:w]$ given by
\begin{equation}\label{eq:proj}
 \sum_{j=0}^d w^{r(d-j)}G_j(L(u)+cw^r)-a w^{rd}=0.
\end{equation}
The map $(c,u)\mapsto(c,G(L(u)+c))$ is dominant since $L$ is surjective over $\mathbb C$. By generic smoothness, over a dense open set of parameters the affine part of \eqref{eq:proj} is smooth. Shrink this open set further to avoid the finitely many critical values $a$ of $G$, which come from $P'(x_i)=0$ for all $i$. Both exclusions can be made over $\Q$.

At $w=0$, put $z=L(u)$. For $z\ne0$ the derivatives with respect to the nonzero coordinates $u_i$ are $r u_i^{r-1}\nabla G_d(z)\cdot b_i$. At least one is nonzero by independence or transversality. On $w=0$, $L(u)=0$ there are at least $d+1$ nonzero coordinates, so $\mathrm dL$ has rank $d$. The radial direction is in its kernel there. In a projective chart the functions $z=L(u)+cw^r$ and $w$ are therefore part of a local coordinate system. This locus has codimension $d$ in the hypersurface, which is consequently normal by Serre's criterion and geometrically integral by connectedness.

It remains to analyse the transverse equation at $z=w=0$. Put
\[
 S_b(z,w)=\sum_{j=0}^d w^{b(d-j)}G_j(z)-a w^{bd}\qquad(1\le b\le r).
\]
We start at $b=r$. Each $S_b=0$ is smooth off the origin by the choice of $a$ on $w\ne0$ and the smoothness of $G_d=0$ at infinity. Blow up the origin. For $b\ge2$ the $w$-chart gives $S_{b-1}=0$ after putting $z=wz'$ and dividing by $w^d$. In any $z_i$-chart put $z=t z'$, $z'_i=1$, $w=t v$. Along $t=0$ the strict transform has equation $G_d(z')=0$ and is smooth there. At $b=1$ the projective hypersurface of the homogeneous polynomial $S_1$ is smooth, so one last blow-up resolves the cone. At every step the multiplicity $d$ equals the ambient codimension of the centre minus one. Adjunction gives discrepancy zero. Hence the transverse singularities are canonical, as are their products with smooth factors. Since $rd-l-1=1$, adjunction in \eqref{eq:proj} gives the canonical sheaf $\mathcal O(1)$. The general fibre is of general type.

The chart $w=1$ of the total family is a graph isomorphic to $\mathbb A^{d+l}$. The part $w=0$ has dimension $d+l-1$ since $G_d(L(u))$ is nonzero as a polynomial. Thus the graph is dense and the family irreducible. By \cite[Proposition 2.1]{DW} there is a dense open subset of the family containing at most $O_{P,r}(1)$ rational points in every rational fibre. On the graph choose a nonzero $g(c,u)$ over $\Q$ vanishing off this open set. Take for $H_G(x)$ any nonzero coefficient of $g(x-L(u),u)$ as a polynomial in $u$. Such a coefficient exists by the invertibility of the substitution.

For each $x$ counted in \eqref{eq:fibre}, at least half of the $u\in[1,Q]^l\cap\Z^l$, $Q=\lfloor M^{1/r}\rfloor$, give $g(x-L(u),u)\ne0$ when $M$ is large, by the polynomial zero bound on a grid. Each gives $c=x-L(u)\in\Z^d$ with $|c|\ll M$. For fixed $c,a$ only boundedly many $u$ are possible and $x$ is then determined. Dividing $O(M^d)$ by $Q^l$ proves \eqref{eq:fibre}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:crit}]
For $d=1$ this follows by orthogonality. For $d=2$, write $P(x)=ax^2+bx+c$. Each nonzero difference $(x-y)(a(x+y)+b)$ occurs $O_{P,\eps}(M^\eps)$ times by the divisor bound. The zero difference occurs at most $2|T|$ times, proving the result. For $d\ge3$ count the solutions of $\sum_{i=1}^{2d}\sigma_i P(t_i)=0$ with the first $d$ signs positive and the others negative. Apply Lemma~\ref{lem:fibre} to each $d$-subset of the indices with its own signs, choosing $2/r<\eps$. If some corresponding polynomial does not vanish, fixing the remaining $d$ variables costs $|T|^d$ and the lemma applies. If all vanish, \eqref{eq:grid} gives $O_{P,\eps}(|T|^{d-1})$ tuples.
\end{proof}

\section{Polynomial sequences and prime cubes}\label{sec:polyapps}
Let $P\in\Z[x]$ have degree $d\ge1$. To count the parameters for which $P(m)$ lies close to the exceptional set, we combine Proposition~\ref{prop:crit} with Theorem~\ref{th:energy}. On short intervals we use the Vinogradov mean value theorem to retain information about the lower powers of $m$.

\begin{theorem}\label{th:poly}
Assume \BL. Suppose $P$ has positive leading coefficient, and write $D=d(d+1)/2$. For $M\ge2$, $0\le H\le M^d$, and $1\le U\le M$, we have
\begin{align}
 \#\{1\le m\le M:\ \exists n\in\B_A,\ |n-P(m)|\le H\}
   &\ll M^{\thk+\eps}(1+H)^{1/d},\label{eq:tube}\\
 \#\{M<m\le M+U:P(m)\in\B_A\}
   &\ll M^{2\thk/(d+1)+\eps}
              \prod_{j=2}^d(1+U^j/M)^{1/D}.\label{eq:short}
\end{align}
Constants may depend on $P,k,A,\eps$. For $\B^{(\eta)}$ under Dirichlet GRH multiply the bounds by $M^{2d\eta}$, provided $0<\eta<\ta/(2kh)$ with $h=d$ in \eqref{eq:tube} and $h=D$ in \eqref{eq:short}.
\end{theorem}
\begin{proof}
Let $T$ be the set in \eqref{eq:tube}. For each $m\in T$ choose one witnessing integer $n_m$. Give $n$ the weight $b(n)=\#\{m\in T:n_m=n\}$. Thus $Z(b)=|T|$ and $b$ is supported up to $O_P(M^d)$. An equality between two sums of $d$ witnesses implies
\[
 \left|\sum_{i=1}^d P(m_i)-\sum_{i=d+1}^{2d}P(m_i)\right|\le 2dH .
\]
For each of the $O_d(1+H)$ integer differences, the number of tuples is bounded by \eqref{eq:pcrit}, by taking absolute values in Fourier inversion. Hence
\[
 E_d(b)\ll (1+H)M^\eps |T|^d,\qquad
 |T|^{2d}\ll M^{d\thk+\eps}(1+H)|T|^d
\]
by Theorem~\ref{th:energy}. This proves \eqref{eq:tube}.

For \eqref{eq:short} take $M,U$ integral by rounding the endpoints. Let $S$ consist of integers $1\le u\le U$ for which $P(M+u)\in\B_A$. Place one unit of mass on the corresponding target for each $u\in S$, adding multiplicities as above. Write
\[
 P(M+u)=\sum_{j=0}^d c_j u^j,\qquad
 c_j=P^{(j)}(M)/j!,\qquad |c_j|\asymp_P M^{d-j}
\]
for sufficiently large $M$. With $D=d(d+1)/2$ as in Theorem~\ref{th:poly}, any tuple counted by $E_D(b)$ satisfies
\[
 \sum_{j=1}^d c_j\Delta_j=0,\qquad
 \Delta_j=\sum_{i=1}^{D}u_i^j-\sum_{i=D+1}^{2D}u_i^j .
\]
Once $\Delta_1,\dots,\Delta_{j-1}$ have been specified, $\Delta_j$ lies in an interval of length at most
\[
 \frac{2D}{|c_j|}\sum_{i=j+1}^d|c_i|U^i\ll_P U^{j+1}/M
 \qquad(1\le j<d).
\]
The last coordinate is determined. Thus at most $O_P(\prod_{j=2}^d(1+U^j/M))$ different vectors occur.

For each vector, orthogonality bounds its multiplicity by
\begin{equation}\label{eq:bdg}
 \int_{\T^d}\left|\sum_{u\in S} e(\alpha_1u+\cdots+\alpha_d u^d)\right|^{2D}
     \dd\boldsymbol\alpha\ll_{d,\eps} U^\eps |S|^D.
\end{equation}
For $d\ge3$ this follows from Bourgain, Demeter and Guth \cite[Theorem 4.1]{BDG}. Take points $u/U$, coefficients $\1_S(u)$ and exponent $2D$, then average over expanding balls, using periodicity after rescaling each coordinate by $U^{-j}$. For $d=1$ this is immediate. For $d=2$ one can also count directly. Fixing the sum and sum of squares of a triple fixes $(x-y)^2+(x-y)(y-z)+(y-z)^2$. A nonzero value has $O_\eps(U^\eps)$ such pairs of differences by the divisor bound in the Eisenstein integers, and zero forces both differences to vanish. The sum then fixes the triple.
It follows that
\[
 |S|^{2D}\ll_{P,A,\eps} M^{d\thk+\eps}|S|^D
                        \prod_{j=2}^d(1+U^j/M)
\]
by Theorem~\ref{th:energy}. This proves \eqref{eq:short}. In either argument the power version contributes an extra factor $M^{2dh\eta}$ before taking the $h$th root, as claimed.
\end{proof}

\subsection*{Applications to the missing classes}
Assume \BL\ and let $P$ be as in Theorem~\ref{th:poly}. Suppose $\chi_k=1$ and write $q=p^{\nu+1}$. For each even $z$ with $|z|\le p^\nu-3$ choose $r_z\equiv z\bmod q$ and $r_z\equiv 2k\bmod K(k)$ by the Chinese remainder theorem. Put
\[
                n_m=r_z+qK(k)P(m).
\]
Then $p^k+n_m$ is in a missing class for $2k+1$ terms. Lemma~\ref{lem:force} and Theorem~\ref{th:poly} give
\[
 R_{2k+1}(p^k+n_m)=(2k+1)L_{2k}(n_m)
                +O_{k,P,A}\big(m^d(\log(2m))^{-A}\big)
\]
except for $O_{k,P,A,\eps}(M^{\thk+\eps})$ positive integers $m\le M$, taking fixed least nonnegative $r_z$. For example, $k=9$ has $K(9)=2$, $q=27$ and seven such classes. The choice $z=0$ gives $3^9+54P(m)$ as a sum of nineteen distinct ninth powers of primes outside this exceptional set.

\begin{proof}[Proof of Theorem~\ref{th:cubes}]
Every odd $n\ge3$ with $9\nmid n$ lies in $\Ac_7$. By Theorem~\ref{thm:R} and \eqref{eq:density},
\[
 R_{3,7}(n)\sim L_{3,7}(n)\asymp n^{4/3}(\log n)^{-7}.
\]
For odd multiples of $9$ we use \eqref{eq:forced3}. Here $k=3$, $\theta_3=1/4$, $q=9$, $K(3)=2$ and $z=0$. Outside the exceptional set in the preceding argument we obtain
\[
 R_{3,7}(18P(m)+27)=7 L_{3,6}(18P(m))
                  +O_{P,A}(m^d(\log(2m))^{-A}),
\]
for $m\le M$. Since $18P(m)\in\Ac_6$ for large $m$, we take $A>6$ and apply \eqref{eq:density} to obtain $R_{3,7}(18P(m)+27)\asymp_P m^d(\log m)^{-6}$ outside the exceptional set. For $d=3$ apply \eqref{eq:short} to $18P$ with $U=M^{1/3}$. The product is bounded and $2\theta_3/(d+1)=1/8$.
\end{proof}

\subsection*{Prescribing the last prime}
For a positive integer $v$ and a prime $p$, let $R(v;p)$ denote the number of representations counted by $R_{k,2k+1}(v)$ in which $p_{2k+1}=p$. Thus, with $n=v-p^k$,
\[
 R(v;p)=\#\bigl\{(p_1,\ldots,p_{2k})\in(\mathcal P\setminus\{p\})^{2k}:
 \textstyle\sum_{i=1}^{2k}p_i^k=n,\quad p_i\ne p_j\ \text{for } i<j\bigr\}.
\]
\begin{corollary}\label{cor:prescribed}
Assume \BL. For all but $O_{k,A,\eps}(v^{\thk/k+\eps})$ of the primes $p$ with $n\in\Ac_{2k}$,
\[
                 R(v;p)=L_{2k}(n)+O_{k,A}(n(\log n)^{-A}).
\]
For cubes the exceptional count is $O(v^{1/12+\eps})$. For $Y<p\le Y+U$, with $Y\asymp v^{1/3}$ and $1\le U\le Y$, it is also
\[
          O_{A,\eps}\left(Y^{1/8+\eps}
             ((1+U^2/Y)(1+U^3/Y))^{1/6}\right).
\]
\end{corollary}
\begin{proof}
Put $T=\{1\le t\le v^{1/k}: v-t^k\in\B_A\}$ and $B=\{v-t^k:t\in T\}$. Translation and reflection cancel in the energy, so Proposition~\ref{prop:crit} gives $E_k(B)\ll v^\eps |T|^k$. Theorem~\ref{th:energy} gives $|T|\ll v^{\thk/k+\eps}$. Removing the representations of $n$ containing $p$ costs $O(n^{1-1/(2k)+\eps})$ by Section~\ref{sec:major}. For the interval estimate repeat the proof of \eqref{eq:short} using \eqref{eq:bdg} with $D=6$ and $v-(Y+u)^3$. The constant term cancels and the other coefficients are $-3Y^2,-3Y,-1$. The support is bounded by $v\asymp Y^3$, giving the stated bound.
\end{proof}
For $9\mid v$ the only possible prime with $v-p^3\in\Ac_6$ is $3$. A bound for the number of exceptional primes therefore cannot settle this class pointwise.

\section*{Acknowledgement of assistance}
OpenAI Codex (GPT-6) assisted with this research and the preparation of this paper.

\end{document}